\documentclass[11pt]{article}
\usepackage[margin=.94in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz,graphicx,xcolor,microtype}
\usepackage[colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!48!black,citecolor=blue!45!black]{hyperref}
\definecolor{inkblue}{RGB}{35,84,121}
\definecolor{inkorange}{RGB}{154,69,28}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks
\title{\bfseries Common and uncommon graphs with identical local subgraph counts}
\author{Research draft for verification}
\date{23 November 2026}
\begin{document}\maketitle
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000052}{\underline{Proofs and People project P000052}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}For every radius $R$, there are two connected bridgeless three-chromatic graphs of the same order and maximum degree four with opposite commonness status. They agree on every tree homomorphism count, every induced count on at most $R$ vertices, and the entire multiset of rooted radius-$R$ neighbourhoods. The construction uses finite covers and a classification of common bridgeless graphs without even cycles. Separate examples have the same cycle matroid and agree on all vertex-transitive hosts, or are two-connected subcubic planar uncommon graphs passing every regular-colouring test.\end{abstract}
A covering map gives every vertex a bijection on its incident edges, so a tree homomorphism lifts uniquely after its root lift is specified. This explains how two covers of the same degree can share infinitely many counts. Commonness can nevertheless detect whether the cycle lengths of the two covers agree. The construction below arranges both behaviours over a single base while making all the short neighbourhoods trees.

The equal-length positive direction is the cycle-gluing theorem of Behague, Morrison and Noel \cite{BMN}. The mixed-length argument extends a disjoint-cycle example from Lee's thesis and the triangle--pentagon example of Cs\'oka, Hubai and Lov\'asz \cite{LeeThesis,CHL}. For the broader meaning of tree counts see Dvo\v r\'ak and Dell, Grohe and Rattan \cite{Dvorak,DGR}; their results connect homomorphism counts with colour refinement. Whitney's work gives the classical setting for the cycle-matroid comparison \cite{Whitney}. The distinctions involving general regular hosts use Lee and Noel's triangle-and-edge inequalities \cite{LeeNoel}. These are three different pairs of examples with different hypotheses.
For a finite graph $F$ and a bounded symmetric kernel $X$ on $[0,1]^2$, write
\[
 t(F,X)=\int_{[0,1]^{V(F)}}\prod_{uv\in E(F)}X(x_u,x_v)\,\prod_{u\in V(F)}dx_u.
\]
For a graphon $0\le W\le1$, its two colours are $W$ and $1-W$. The minimum over $W$ of the sum of the two colour densities is $c(F)$, the Ramsey multiplicity constant. The random benchmark is $2^{1-e(F)}$, and $F$ is common when the minimum equals this value. Equivalently, with $U=2W-1$ the normalized objective $M_F(U)=(t(F,1+U)+t(F,1-U))/2$ is at least one for every $|U|\le1$. Cut compactness and continuity of fixed graph densities are used in the form in \cite{Lovasz}.
\tableofcontents\medskip
\section{Odd cacti and commonness under finite covers}
\label{sec:odd-cactus-covers}

A cactus is a connected graph in which every edge belongs to at most one
simple cycle. We call it an odd cactus when all its cycles have odd
length. A connected bridgeless odd cactus with at least one edge is
obtained by starting with a single odd cycle and successively attaching
another odd cycle at one vertex. Indeed, its blocks are cycles and its
block-cutpoint incidence graph is a tree. In fact, every connected graph
without an even cycle is a cactus. Otherwise a $2$-connected block
that is not a cycle contains a theta subgraph (a cycle together with a
chord or an ear). Two of its three internally disjoint paths have the
same parity and form an even cycle. Thus the next theorem applies to
every connected bridgeless graph without an even cycle.

\medskip
\noindent\textbf{Theorem (odd cacti).}
A connected bridgeless odd cactus with at least one edge is common if and
only if all its cycles have the same length. If two cycle lengths occur,
then for every $\varepsilon>0$ there is a regular graphon $W$ of degree
$1/2$ with $\|W-1/2\|_\infty<\varepsilon$ such that
\[
 t(H,W)<2^{-e(H)}\qquad\text{and}\qquad t(H,1-W)<2^{-e(H)}.
\]

\medskip
\noindent\emph{Proof.}
When all cycles have length $g$, the cactus is a simple $C_g$-tree.
Its commonness follows from the theorem of Behague, Morrison and
Noel~\cite{BMN}, applied with both graphs equal to $H$ and both colour
densities equal to $1/2$.

For the converse let $n_j$ be the number of cycles of length $j$.
On the uniform four-point space $\{-1,1\}^2$, let
$\chi_1(x)=x_1$, $\chi_2(x)=x_2$, and $\chi_3(x)=x_1x_2$. Put
\[
 U_r(x,y)=r\chi_1(x)\chi_1(y)-\chi_2(x)\chi_2(y)-\chi_3(x)\chi_3(y),\qquad 1\le r\le2.
\]
The three nonconstant characters are mutually orthonormal eigenfunctions
of the associated integral operator, with eigenvalues $r,-1,-1$.
The constant function has eigenvalue zero and all remaining eigenvalues
are zero. Consequently, for every odd $j$ and $0<s<1/4$,
\[
 t(C_j,1\pm sU_r)=1\pm s^j(r^j-2).
\]
Coordinatewise multiplication by any fixed element of $\{-1,1\}^2$
preserves each kernel $1\pm sU_r$. This transitive action makes the
rooted density of each cycle independent of its root value. Integrating
the terminal cycle blocks one after another therefore gives
\begin{equation}
 t(H,1\pm sU_r)=\prod_j\bigl(1\pm s^j(r^j-2)\bigr)^{n_j}.
 \label{eq:cactus-spectrum-product}
\end{equation}
For fixed $s$, the continuous function $\sum_j n_js^j(r^j-2)$ is
negative at $r=1$ and positive at $r=2$. At a root in $(1,2)$ neither
list of positive factors in \eqref{eq:cactus-spectrum-product} is
constant. In fact the weighted sum of their deviations from one vanishes,
and vanishing of every individual deviation would require both $r^j=2$
and $r^{j'}=2$ for distinct lengths $j,j'$. The factors in each list,
with their multiplicities, thus have arithmetic mean one and geometric
mean strictly less than one. Both products are strictly less than one.
Now take $W=(1+sU_r)/2$. It has degree $1/2$, and its uniform distance
from $1/2$ is at most $2s$. This proves the theorem.\hfill$\square$

The negative direction extends Lee's result for the disjoint union of
two different odd cycles~\cite[Theorem~3.5.16]{LeeThesis}.
Cs\'oka, Hubai and Lov\'asz proved that a triangle and a pentagon
identified at one vertex fail even weak local commonness
\cite[Proposition~4.3]{CHL}.

\subsection*{An obstruction for graphs with even cycles}

The same spectral construction gives a sufficient condition on arbitrary
graphs. Say that the even girth is $\infty$ if no even cycle exists.
\begin{theorem}
Let $g<h$ be the two smallest distinct odd cycle lengths in a finite graph
$H$. If the even girth of $H$ is at least $2h$, then in regular graphons
arbitrarily close to $1/2$ in $L^\infty$, both colour densities of $H$
are strictly below $2^{-e(H)}$. Every disjoint power of $H$ is uncommon.
\end{theorem}
\begin{proof}
Let $n_j$ count the simple $j$-cycles of $H$. Fix an integer $N$ to be
chosen later. On a sufficiently large elementary abelian $2$-group, form
a kernel $U_r(x,y)=\sum_i\lambda_i\chi_i(x)\chi_i(y)$ using distinct
nonconstant characters. The eigenvalues consist of $N$ repetitions of
$r,-1,-1$. For $r\in[1,2]$ the kernel is bounded by $4N$, invariant
under simultaneous translations, and has zero row integrals. An odd
$j$-cycle has density $N(r^j-2)$ and a $2h$-cycle has density
$N(r^{2h}+2)$.

Expand $t(H,1\pm sU_r)$ over edge subsets. A chosen subgraph with a
bridge has signed density zero: condition on the endpoints of the bridge,
use constancy of the rooted densities on its two sides by translation
invariance, and integrate the bridge. A contributing edge subset of size
at most $2h$ is consequently either empty, a single $2h$-cycle, or a
union of odd cycles whose connected components are cacti. Indeed any
theta subgraph of such a selection would have an even cycle omitting an
entire path of the theta and hence of length less than $2h$.
Conversely any collection of distinct odd cycles of total length at most
$2h$ has a cactus union, by the same theta argument. The constituent
cycles are edge-disjoint and are recovered uniquely from their union.
Translation invariance factors their densities at each gluing vertex.
Coefficient comparison through order $2h$ now gives
\[
 t(H,1\pm sU_r)=
 \prod_{j\ {\rm odd}}(1\pm x_j)^{n_j}
  + n_{2h}N(r^{2h}+2)s^{2h}+O_{H,N}(s^{2h+1}),
 \qquad x_j=Ns^j(r^j-2),
\]
uniformly on $1\le r\le2$.

As in the four-point construction, choose $r=r(s)$ so that
$\sum_{j\ {\rm odd}}n_jx_j=0$. Dividing by $Ns^g$ shows that
$r(s)\to2^{1/g}$. In particular
$x_h/(Ns^h)\to 2^{h/g}-2>0$. All $x_j$ with $j\ge h$ are
$O_H(Ns^h)$, and the cancellation gives the same bound for $x_g$.
For fixed $N$, Taylor's theorem for $\log(1\pm x)$ gives
\[
 \prod_{j\ {\rm odd}}(1\pm x_j)^{n_j}
 =1-\tfrac12\sum_{j\ {\rm odd}}n_jx_j^2+o_{H,N}(s^{2h}).
\]
The deficit is thus at least $c_H N^2s^{2h}$ to leading order, whereas
the $2h$-cycles cost at most $C_H Ns^{2h}$. Fixing $N$ sufficiently large
and then $s$ sufficiently small makes both normalized densities strictly
less than one. The graphon $(1+sU_{r(s)})/2$ has constant degree $1/2$.
\end{proof}

\begin{corollary}\label{cor:two-edge-edit}
Fix odd integers $3\le g<h$. In any graph containing a cycle and having
girth at least $4h$, one can add just two edges to obtain a graph of
girth $g$ whose every disjoint power is uncommon. The two edges can be
placed on any chosen cycle.
\end{corollary}
\begin{proof}
Along the chosen cycle take two consecutive subpaths of lengths $g-1$
and $h-1$ meeting only at their common endpoint. Add a chord between the
ends of each subpath. These are new edges by the girth assumption. The
two designated cycles in the resulting graph have lengths $g$ and $h$.

Let $C$ be any cycle of length less than $2h$ in the resulting graph.
The subgraph consisting of its original edges together with the two
original subpaths has fewer than $2h+(g-1)+(h-1)<4h$ edges. It is
therefore a forest. Adding the two chords to that forest creates exactly
the two designated simple cycles: the unique forest paths between the
two pairs of chord endpoints meet at only one vertex. For example, this
also follows by observing that their two fundamental cycles span the
cycle space, while their union has a vertex of degree four. Thus $C$
is a designated cycle, and the theorem applies.
\end{proof}
In particular any desired minimum degree or vertex connectivity already
present in the host survives the edit, and the chromatic number cannot
decrease. Taking $g=3$, $h=5$ gives the uniform girth hypothesis $20$.

A related consequence is that any graph containing two cycles meeting
in at most one vertex admits uncommon subdivisions of arbitrarily large
girth. Subdivide their edges so that the resulting cycle lengths are
distinct odd integers $g<h$, with $g$ as large as desired. Replace every
other edge by a path of length at least $2h$. Every further cycle then
has length at least $2h$, so the theorem again supplies a witness for
all disjoint powers.

\subsection*{When a cover can be common}

A $d$-sheeted graph cover $\pi:Y\to X$ is a graph homomorphism with
$d$ vertices above each vertex of $X$ that induces bijections between
the corresponding neighbourhoods. A cover of a bridgeless cactus is
bridgeless. Indeed, every edge of $Y$ lies over an edge of a cycle
$C$ of $X$, and the inverse image of $C$, using only edges over $C$,
is a disjoint union of cycles.

\medskip
\noindent\textbf{Theorem (common odd-cactus covers).}
Let $X$ be a connected bridgeless odd cactus with $k\ge2$ cycles of
lengths $\ell_1,\ldots,\ell_k$, and let $d\ge2$. A connected $d$-sheeted
cover of $X$ that is both an odd cactus and common exists if and only if
there is an odd integer $L$ for which, up to permutation,
\[
 (\ell_1,\ldots,\ell_k)=(L,\ldots,L,L/d).
\]
In particular $d$ must be odd, and a common base in this class has no
nontrivial connected common cover within the class.

\medskip
\noindent\emph{Proof.}
If such a cover $Y$ exists, the preceding theorem gives a common odd
length $L$ for all its cycles. For each base cycle of length $\ell_i$,
each component in its inverse image wraps an integer number of times
around that cycle. Hence $\ell_i$ divides $L$. The number of components
in this inverse image is $d\ell_i/L$, by counting edges. All these
lifted cycles are distinct and together cover every edge of $Y$.
Since $Y$ is a cactus, they are all its cycles.

The cycle rank of a connected cactus is its number of cycles. The
$ d$-sheeted cover has $d\,v(X)$ vertices and $d\,e(X)$ edges, so its
cycle rank is $d(k-1)+1$. Summing the numbers of lifted cycles yields
\[
 \sum_{i=1}^k\left(1-\frac{\ell_i}{L}\right)=1-\frac1d .
\]
Each nonzero summand is at least $2/3$, since $L/\ell_i$ is an odd
integer greater than one. The right side lies strictly between zero and
one, so exactly one summand is nonzero. Its base cycle has length $L/d$.

Conversely, orient one edge $uv$ of the cycle of length $L/d$. Form a
cover on $V(X)\times\mathbb Z/d\mathbb Z$ by lifting every other edge
within each sheet and lifting $uv$ as $(u,i)(v,i+1)$ for all $i$.
The exceptional base cycle lifts to one cycle of length $L$ containing
all sheets. Every component attached to that base cycle at a single
vertex lifts as one unchanged copy at each corresponding lifted vertex.
Thus the cover is connected, remains an odd cactus, and has only
$L$-cycles. The first theorem proves its commonness.\hfill$\square$

\subsection*{Identical small and tree homomorphism counts}

\noindent\textbf{Corollary.}
For each integer $R\ge1$ there are connected, bridgeless,
$3$-chromatic graphs $Y_+$ and $Y_-$ of equal order and maximum degree four with the following
properties. The graph $Y_+$ is common and $Y_-$ is uncommon. They have
identical homomorphism counts from every finite tree and from every graph
on at most $R$ vertices. Their multisets of rooted radius-$R$
neighbourhoods also agree.

\medskip
\noindent\emph{Proof.}
Choose odd integers $d\ge3$ and $b>2R+1$. Form $X$ from a $b$-cycle
and a $db$-cycle by identifying a single vertex. Apply the cyclic cover
construction above to one edge of the shorter cycle to obtain $Y_+$.
It has $d+1$ cycles, all of length $db$. Applying the same construction
to one edge of the longer cycle gives $Y_-$, with $d$ cycles of length
$b$ and one cycle of length $d^2b$. These are connected bridgeless odd
cacti. Each is $3$-chromatic because it contains an odd cycle and its
cycle blocks can be properly $3$-coloured successively. Their commonness
statuses follow from the first theorem.

For any tree $T$, a homomorphism $T\to X$ lifts uniquely to either
cover after prescribing the image of a root in its $d$-element fibre.
Hence $\operatorname{hom}(T,Y_\pm)=d\operatorname{hom}(T,X)$.
For a connected graph $F$ on at most $R$ vertices, the image subgraph
of each homomorphism $F\to X$ has fewer vertices than the girth $b$.
It is a tree, so the same lifting count applies. Multiplication over
connected components gives equality for arbitrary $F$ of order at most
$R$. The same holds for injective homomorphisms by inclusion--exclusion
over vertex identifications, and hence also for counts of induced copies
by inclusion--exclusion over missing edges. Finally, a radius-$R$ ball in $X$ is a tree because $b>2R+1$.
The covering map identifies the ball about each lift of its centre with
this base ball. Each rooted ball in $X$ consequently occurs with the
same multiplicity in both covers.\hfill$\square$

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \dx/\centre/\petal/\titletext in {0/{3b}/{3b}/{Common},6/{9b}/{b}/{Uncommon}}{
 \begin{scope}[shift={(\dx,0)}]
 \draw[inkblue,thick] (0,0) circle[radius=.75];
 \node[text=inkblue] at (0,0) {$\centre$};
 \foreach \theta in {90,210,330}{
    \draw[inkorange,thick] (\theta:1.2) circle[radius=.45];
    \node[text=inkorange] at (\theta:1.2) {$\petal$};
    \fill (\theta:.75) circle[radius=1.6pt];
 }
 \node at (0,-1.5) {\textbf{\titletext}};
 \end{scope}
}
\end{tikzpicture}
\caption{Two three-sheeted covers of a $b$-cycle and a $3b$-cycle
sharing a vertex. Each circle carries its cycle length. The marked vertices
have degree four and all suppressed vertices have degree two. In the left
cover the lift of the short base cycle passes through all three sheets.
In the right cover the lift of the long base cycle does so.}
\end{figure}
\section{Two odd cycle lengths in an arbitrary graph}
Let $g<h$ be the two smallest distinct odd lengths of simple cycles
in a finite graph $H$. If $H$ contains no even cycle shorter than $2h$,
then both colours can simultaneously beat the random benchmark from below,
in regular graphons arbitrarily close to the random colouring in uniform
norm. In particular, every disjoint power of $H$ is uncommon. The graph
may have any other odd cycles, arbitrarily many even cycles of length
$2h$ or greater, arbitrary bridges, and arbitrary blocks. Equivalently,
every common graph having two different odd cycle lengths must contain an
even cycle of length at most twice its second distinct odd length minus two.

Write $n_j$ for the number of $j$-cycles. Take a fixed positive integer
$L$, chosen below, and give a vertex $3L$ independent fair sign coordinates.
For $0<t<1/(4L)$ and $1\le r\le2$, set
\[
 U_{t,r}(x,y)=t\sum_{i=1}^L\big(r x_{i1}y_{i1}
                    -x_{i2}y_{i2}-x_{i3}y_{i3}\big).
\]
This is a zero-degree kernel with norm at most $4Lt$. Its nonzero
eigenvalues are $tr$ with multiplicity $L$ and $-t$ with multiplicity
$2L$, by orthonormality of the coordinate functions.
Let $d_j=t^j(r^j-2)$ for odd $j$. Choose $r=r(t)$ so that
\[
                 \sum_{j\ {\rm odd}}n_jd_j=0 .
\]
Continuity and the opposite signs at $1$ and $2$ give such an $r$;
it is unique by strict monotonicity. After division by $t^g$ we get
$r(t)\to 2^{1/g}$. Set $D=2^{h/g}-2>0$. Then
\[
 d_h/t^h\to D,\qquad d_g/t^h\to -(n_h/n_g)D,\qquad
 d_j=o(t^h)\quad(j>h).
\]
In particular all occurring odd-cycle densities $t(C_j,U)=L d_j$
are $O(t^h)$.

Expand $t(H,1+\sigma U)$ over edge subsets for $\sigma=\pm1$.
Terms having a vertex of odd degree vanish: in the expansion into sign
coordinates each colour-coordinate must have even exponent at every
vertex, forcing even total degree there. In particular a bridge can
never occur in a surviving edge subset. On an Eulerian subset with
at most $2h$ edges, every nontrivial block is a cycle. To verify this,
a 2-connected block other than a cycle contains a theta, three internally
disjoint paths with the same endpoints (take a cycle and a nontrivial
ear, including a chord as an ear). Two paths of the same parity give
an even cycle that omits at least one edge of the theta. This would
create an even cycle of length strictly smaller than $2h$.
Also an Eulerian graph has no bridges. Thus every such edge subset is
a vertex-gluing forest of cycles; one containing an even cycle must
be precisely a single $2h$-cycle. For a forest of cycle blocks the
signed density is the product of their cycle traces, because
coordinatewise sign multiplication acts transitively and all one-rooted
cycle densities are constant.

The contributions of all single odd-cycle subsets cancel exactly in
each colour. A subset with at least three odd cycles and at most $2h$
edges gives $O(t^{3h})$. Pairs involving a length greater than $h$
contribute $o(t^{2h})$. Conversely every two distinct cycles with
lengths in $\{g,h\}$ form a cactus with exactly those two blocks:
if they meet in at least two vertices, their union is 2-connected
and not a cycle, has at most $2h$ edges, and the same theta argument
gives a forbidden shorter even cycle. Thus each unordered pair is
counted once and its signed density is the product of the two traces.
The sum of these pair contributions divided by $L^2$ is
\[
 \frac12\left[(n_gd_g+n_hd_h)^2-n_gd_g^2-n_hd_h^2\right]
 =-\tfrac12(n_h+n_h^2/n_g)D^2t^{2h}+o(t^{2h}).
\]
The $n_{2h}$ single even cycles contribute
$Ln_{2h}(2^{2h/g}+2+o(1))t^{2h}$. Finally the finitely many other
subsets with more than $2h$ edges contribute $O_{H,L}(t^{2h+1})$
by the uniform bound. For both signs the coefficient of $t^{2h}$ in
$t(H,1+\sigma U)-1$ is therefore
\[
 -\frac{L^2}{2}(n_h+n_h^2/n_g)(2^{h/g}-2)^2
       +Ln_{2h}(2^{2h/g}+2).
\]
Choose any integer
\[
 L>\frac{2n_{2h}(2^{2h/g}+2)}
             {(n_h+n_h^2/n_g)(2^{h/g}-2)^2}.
\]
The coefficient is strictly negative. Keeping $L$ fixed and sending
$t\downarrow0$ gives simultaneous strict deficits for both colours, as
claimed. Taking disjoint powers raises each positive density to the
same power, preserving both deficits.
\section{Cycle matroids, regular hosts and commonness}
For every integer $s\ge2$ there exist connected outerplanar graphs
$H_+,H_-$ of order $3s$ and size $4s-1$ with isomorphic cycle
matroids such that $H_+$ is common and all disjoint powers of $H_-$
are uncommon. Moreover $t(H_+,X)=t(H_-,X)$ for every vertex-transitive
finite graph or graphon $X$, in particular for every abelian Cayley
graphon in either colour.

Take for $H_+$ a tree of $s$ triangles glued at single vertices and
add $s-1$ pendant leaves. For $H_-$ use $s$ vertex-disjoint triangles,
arranged as a path with one bridge between each consecutive pair.
Outerplanarity follows directly by gluing outerplanar blocks at cutvertices.
In either graph the edge set is a disjoint union of $s$ circuit triples
and $s-1$ coloops, and all circuits are precisely those triples. Thus
any bijection respecting this partition preserves independence on every
edge subset. This gives equality of all Tutte-polynomial data, as well
as the two-variable zero-field Ising partition functions. The additive
bound for pendant forests on triangle vertex-trees proved in the pendant-forest section below gives commonness of $H_+$, since all $s-1$ pendant
edges meet the core. The centered shortest-odd-cycle test gives
uncommonness of every power of $H_-$: $I>0$ while $J=0$ and there are no
even cycles. In a vertex-transitive kernel each triangle and each edge
has constant one-vertex rooted density. Eliminating an end block
therefore gives
\[
        t(H_+,X)=t(H_-,X)=t(K_3,X)^s t(K_2,X)^{s-1}.
\]

\begin{center}
\includegraphics[width=0.84\linewidth]{matroid_figure.png}
\end{center}
In fact equality holds for every $X$ in which both of these rooted
densities are constant almost everywhere. It also holds for arbitrary
colour weights on a vertex-transitive host whenever both weighted
colour kernels have that invariance.

For $s=2$, $H_-$ even satisfies the commonness bound in every regular
graphon, which may have nonconstant rooted triangle density. To see
this, write $U=2W-1=a+V$, where $V\mathbf1=0$, and
$r(x)=t_x(K_3,V)$, $\tau=\int r$.
The rooted density of a triangle in $1+\sigma U$ is
$(1+\sigma a)^3+\sigma r(x)$, for $\sigma=\pm1$.
Gluing their roots by the bridge gives
\[
 t(H_-,1+\sigma U)=(1+\sigma a)
       ((1+\sigma a)^3+\sigma\tau)^2+\sigma\langle r,T_V r\rangle.
\]
The last term cancels on averaging over the two signs. Hence the
two-colour objective of $H_-$ on every regular graphon equals that
of $2K_3\sqcup K_2$, which is common by Lee and Noel, Corollary 2 of
\emph{Disconnected common graphs via supersaturation}.
In particular no regular host witnesses the uncommonness of this
six-vertex barbell.

The failure of regular hosts persists at arbitrarily large girth and
arbitrarily large separation of the cyclic blocks. Let $L_{g,k}$ consist
of two vertex-disjoint $g$-cycles joined by a $k$-edge path, for odd
$g\ge3$ and $k\ge1$. Every disjoint power of $L_{g,k}$ is uncommon by
the centered shortest-odd-cycle test ($I>0$, $J=0$). Yet on every
regular graphon its two-colour objective is at least that of
$2C_g\sqcup P_{k+1}$, with exact equality whenever $k$ is odd.
In fact, write $d_\sigma=1+\sigma a$ in the preceding notation and
$r_g(x)=t_x(C_g,V)$. Its rooted cycle density in $1+\sigma U$ is
$d_\sigma^g+\sigma r_g(x)$, since each nonempty proper subset of
the cycle edges has a leaf away from the root. The path integral
operator is $d_\sigma^k J+\sigma^k T_V^k$, where $J$ is projection
onto constants. The difference between the two graphs in colour
$\sigma$ is therefore exactly
$\sigma^k\langle r_g,T_V^k r_g\rangle$. It cancels when $k$ is odd
and is nonnegative when $k$ is even. By the sharp disjoint-forest
cycle budget, for $g\ge9$ and $k(k+1)\le2g(g-1)$ the comparator is
globally common. Above this integer threshold the Eulerian-profile
test already witnesses uncommonness on a regular balanced two-step
graphon. It follows that for every odd $g\ge9$ the graph $L_{g,k}$
passes all regular graphons if and only if $k(k+1)\le2g(g-1)$.
This yields connected subcubic planar examples of unbounded girth
even with $k$ tending to infinity.

In fact the regular-host criterion holds for every odd $g\ge3$,
with the single exception $(g,k)=(3,3)$, which fails. For
$g=3,5,7$ the positive endpoints are respectively $k=2,5,8$.
In the range $(1+a)^g\le3$, the two-sign H\"older estimate for the
disjoint comparator reduces to $f_g(a)^2\ge f_{-k}(a)$, which is
monotone in $k$ in the required direction. Set $x=a^2$ and
$P_j(x)=\sum_l\binom j{2l}x^l$. The inequality to check becomes
$F(x)=(P_g(x)^2(1-x)^k-P_k(x))/x\ge0$. For the indicated three
endpoint pairs take respectively $Q=4,16,25$; then $x\le1/Q$ by the
range assumption. Writing $F(x)=\sum_j c_jx^j$, direct substitution
in the binomial formula gives respectively $c_0=3,5,6$ and
$\sum_{j\ge1}\max(0,-c_j)Q^{-j}<1.26,1.02,2.43$. Thus $F>0$.
When $(1+a)^g>3$ the dense colour alone suffices by the odd-cycle
trace bound $t(C_g,1+U)\ge(1+a)^g-1$. For $(g,k)=(3,3)$ use
$W=p+\lambda s\otimes s$ with a fair sign $s$, $p=1/2+\delta$ and
$\lambda^3=(1-p)^3-p^3$. For small $\delta\ne0$ this is a regular
graphon and the normalized objective of both graphs equals
$(1-4\delta^2)^3(1+12\delta^2)<1$.

\paragraph{Two-connected examples invisible to all regular colourings.}
Take an even number $n\ge4$ of odd $g$-cycles. Mark two distinct vertices
of each cycle at the same prescribed distance, and join the exit of each
to the entrance of the next around a ring by a new path of even length
$k\ge2$, with $nk>2g$. This is a two-connected subcubic planar graph.
Every cycle outside the $n$ original cycles uses all $nk$ connecting
edges, so the shortest odd cycles are vertex-disjoint and the graph has
no even cycle of length at most $2g$. Thus $I>0$ and $J=c=0$; every
disjoint power is uncommon.

Nevertheless it passes the commonness inequality for every regular graphon
when $g\ge6n-3$ and $(nk)(nk+n-1)\le n(n-1)g(g-1)$.
For one regular colour $G$ of degree $d$, let $S$ be the two-rooted kernel of
a single $g$-cycle at the marked vertices. It is symmetric by a cycle
reflection. Writing $T=T_G$, the one-colour density is
$\operatorname{Tr}[(ST^k)^n]=\operatorname{Tr}[(T^{k/2}ST^{k/2})^n]$.
The latter operator inside the power is self-adjoint. As $n$ is even,
spectral Jensen at $\mathbf1$ bounds the trace from below by
$\langle\mathbf1,T^{k/2}ST^{k/2}\mathbf1\rangle^n
=d^{nk}t(C_g,G)^n$. Apply the cycle--forest theorem with $nk$
independent edges. For example one may take $(n,g,k)=(4,21,12)$.
For arbitrarily large odd $g$, taking $n=4$ and an even $k$ within
two of $3g/5$ satisfies the same inequalities. This supplies examples
of unbounded girth, all defeating every disjoint power in irregular
colourings. Above the displayed edge budget the regular rank-one
Eulerian test detects uncommonness, since all cycles besides the
$n$ pages have length greater than $2g$.

\section{A three-class incidence witness}\label{sec:incwitness}
Let the odd girth of $H$ be $g$, and suppose there is no even cycle shorter than $2g$. Write $A=\sum_v\binom{d_v}{2}$, let $k_v$ count $g$-cycles through $v$, and set $I=\sum_vk_v(d_v-2)$ and $J=\sum_v\binom{k_v}{2}$. If $I^2>4AJ$, then both colour densities can be made strictly less than random, arbitrarily close to random in the uniform norm.
On three classes of weights $(1,1,Q)/(Q+2)$ take
\[
 B=\begin{pmatrix}1&0&-1/Q\\0&-1&1/Q\\-1/Q&1/Q&0\end{pmatrix}.
\]
It has zero degree and its nonzero operator eigenvalues are $\pm\lambda$ with $\lambda^2=1/(Q(Q+2))$. Its rooted $g$-cycle function is $\tau=\lambda^{g-1}(1,-1,0)$; its $2g$-cycle density is $\|\tau\|_2^2/Q$. Use $U=zB-az^g(\tau(x)+\tau(y))$, where $a=I/(2A)$. Swapping the first two classes negates $U$. Every term with a connected component of odd edge size vanishes. A pure $B$ term vanishes at a leaf. Up to $2g$ edges an even-sized nonvanishing connected pure selection is a $2g$-cycle or two $g$-cycles meeting at one vertex. To see this, a noncycle block contains a theta and hence a shorter even cycle. In a cactus with minimum degree two and a bridge there are at least two terminal cycles and a bridge, already more than $2g$ edges. The products of two separate $g$-cycle terms vanish by zero mean.
For one degree-correction edge and at most $g$ ordinary edges, expand the correction as a sum of one-root functions. After deleting that edge every ordinary leaf except possibly the marked root gives zero. A nonempty such component must contain a cycle, hence has at least $g$ edges. At equality this is just a $g$-cycle through the marked root; the unused edge is pendant (a chord would give a shorter cycle). Two degree-correction edges at this order can only contribute as an adjacent pair. Thus the coefficient of $z^{2g}$, divided by $\|\tau\|_2^2$, is
\[
 Aa^2-Ia+J+\#C_{2g}(H)/Q .
\]
All lower nonconstant coefficients vanish. Choose $Q$ sufficiently large to make this expression negative and then choose $z>0$ sufficiently small. This finite calculation is the incidence argument from the small-graph working draft and applies to every disjoint power by multiplication of the two equal densities.
\section{Forest bounds used by the regular-colouring examples}
The comparison in the colour-regular cases above uses the odd-cycle and forest estimates developed in the earlier draft \cite{OddDraft}. We include the scalar reduction and the sufficient bounds needed here. 
For a graph $H$ with $m$ edges, let $N_j(H)$ be the number of $j$-edge
subsets all of whose vertex degrees are even. Write $g$ for its odd girth.
If $H$ contains no even cycle shorter than $2g$, commonness implies
\begin{equation}\label{eq:eulerbudget}
 4\binom m2N_{2g}(H)\ \ge\ N_g(H)^2(m-g)^2 .
\end{equation}
In fact it suffices to assume there is no nonempty even-cardinality
Eulerian subset smaller than $2g$. These formulations are equivalent,
by decomposing an Eulerian subset into edge-disjoint cycles.
Here $N_g$ is the number of shortest odd cycles. More generally, the full
Eulerian profile gives the necessary family
\[
 \frac12\sum_{\sigma=\pm1}\sum_{j=0}^m
 N_j(H)(\sigma z)^j(1+\sigma a)^{m-j}\ge1
 \qquad (|a|+|z|\le1).
\]
Indeed take a fair sign $s(x)$ on $[0,1]$ and evaluate both colours
$G_\sigma(x,y)=1+\sigma(a+z s(x)s(y))$ in the normalization where the
random benchmark is $1$. The surviving selections of sign edges are
exactly the Eulerian subsets. Put $a=bz^g$ and send $z\to0$.
The coefficient of $z^{2g}$ is
$\binom m2 b^2 + N_g(m-g)b+N_{2g}$, which must be nonnegative for
every real $b$. This proves \eqref{eq:eulerbudget}; strict violation has
a witness arbitrarily close to the random colouring in uniform norm.

\paragraph{Exactness at the integer level.}
Fix $n\ge2$. Let $H$ be a cactus, possibly disconnected, with exactly
$n$ cycles, all of the same odd length $g$, and $h$ other edges. Its
necessary condition \eqref{eq:eulerbudget} becomes
\begin{equation}\label{eq:oddcount}
  h(h+n-1)\le n(n-1)g(g-1).
\end{equation}
Indeed $N_g=n$, $N_{2g}=\binom n2$, and $m=ng+h$. Every violation,
for every attachment pattern, certifies uncommonness.

For every odd $g\ge 6n-3$,
condition \eqref{eq:oddcount} is necessary and sufficient if the
$h$ other edges make up a forest disjoint from all cycle components.
The cycles themselves may be disjoint or arranged as any vertex-gluing
forest of cycles. Consequently the maximum allowable forest size in
this class is exactly
\[
 \left\lfloor\frac{\sqrt{(n-1)^2+4n(n-1)g(g-1)}-(n-1)}2\right\rfloor .
\]
For each $n$ there are infinitely many odd $g$ with global commonness
at literal equality in \eqref{eq:oddcount}; one more edge forces
uncommonness. The common examples, including at equality, can use
arbitrary forests of the indicated size.

More generally, the forest may be replaced by any disjoint $h$-edge
Sidorenko graph $S$, namely one satisfying $t(S,W)\ge (\int W)^h$
for every graphon $W$. Then \eqref{eq:oddcount} is globally sufficient
for odd $g\ge6n-3$ without any further condition on $S$. If $S$ has
girth at least $2g$, the sharper incidence inequality obtained using the
rank-$L$ projection gives \eqref{eq:oddcount} as a necessary condition
even when $S$ has $2g$-cycles. Thus the same exact classification
applies. For example $S$ may contain any collection of even
cycles of length at least $2g$, as well as a forest.

\paragraph{Reduction to two scalar moments.}
For an arbitrary graphon $W$, normalize the colours to $G_+=2W$,
$G_-=2(1-W)$ and exchange them so their integrals are $1\pm a$, $a\ge0$.
Write $A_\sigma=t(C_g,G_\sigma)$, and set
$f_s(a)=((1+a)^s+(1-a)^s)/2$ for real $s$ and $0\le a<1$.
The strong commonness of odd cycles (Kim--Lee) gives
$(A_++A_-)/2\ge f_g(a)$. The forest inequality gives
$t(F,G_\sigma)\ge(1+\sigma a)^h$.

For every vertex-gluing forest $X$ of $n$ copies of $C_g$ and any
nonnegative bounded kernel $G$, we have $t(X,G)\ge t(C_g,G)^n$.
For completeness, first take $G$ strictly positive and finite-step.
On one cycle, give the sampled vertices their Gibbs law proportional
to the edge weight product relative to the independent vertex law.
Its one-vertex marginal $q$ is the same at every vertex by rotation.
Glue independent copies of this law conditionally at each articulation
vertex, starting separately in each component. The resulting law
preserves all cycle marginals. Its relative entropy with respect to
product vertex law is the sum of the $n$ bag relative entropies minus
$D(q\Vert\text{vertex law})$ for each identification. The variational
inequality for the log integral of the full weight product now gives
$\log t(X,G)\ge n\log t(C_g,G)$, since the expected log weight adds
across bags. Approximation by finite partitions and then adding and
removing a positive constant gives the general case. For disjoint
cycles this bound is an identity.

Thus the normalized mean for $H=X\sqcup F$ is at least
$\frac12\sum_\sigma A_\sigma^n(1+\sigma a)^h$. H\"older gives
\begin{equation}\label{eq:oddholder}
 \frac{t(H,G_+)+t(H,G_-)}2\ge
 \frac{f_g(a)^n}{f_{-h/(n-1)}(a)^{n-1}}.
\end{equation}
The endpoint $a=1$ is immediate. We shall use \eqref{eq:oddholder}
when $(1+a)^g\le3$. In the complementary range the plus colour alone
suffices. In detail, the leading eigenvalue $\lambda_1$ of $T_{G_+}$
is at least $1+a$ by Rayleigh's principle. All its eigenvalues are
at least $-1$, because for real $v$,
\[
 \langle v,T_{G_+}v\rangle\ge-4\|v_+\|_1\|v_-\|_1
 \ge-\|v\|_1^2\ge-\|v\|_2^2.
\]
The squares of the negative eigenvalues sum to at most
$\int G_+^2-\lambda_1^2\le 2(1+a)-(1+a)^2=1-a^2$.
The odd trace gives $A_+\ge(1+a)^g-1\ge2$, so the plus term
$A_+^n(1+a)^h$ exceeds the target $2$.

\paragraph{The scalar inequality exactly at the boundary.}
Let $\alpha=n/(n-1)$, and let $r>0$ solve $r(r+1)=\alpha g(g-1)$.
Condition \eqref{eq:oddcount} means $h/(n-1)\le r$.
Writing $u=\operatorname{arctanh}a$ gives
$f_s(a)=\cosh(su)/\cosh(u)^s$. In particular $f_{-r}$ increases with
$r\ge0$. It suffices to prove
\[
 n\log\cosh(gu)-(n-1)\log\cosh(ru)
 \ \ge\ [ng+(n-1)r]\log\cosh u .
\]
All quadratic terms cancel by the defining relation. Set
$\psi(x)=x^2/2-\log\cosh x$. The assertion is exactly
\[
 (n-1)\psi(ru)-n\psi(gu)+[ng+(n-1)r]\psi(u)\ge0 .
\]
For $0<x\le2$ we have $x\psi'(x)\ge3\psi(x)$. To see this let
$q(x)=x\psi'(x)-3\psi(x)$. Its second derivative is
\[
 q''(x)=\tanh x\,[2x\operatorname{sech}^2 x-\tanh x].
\]
The bracket changes sign at most once, from positive to negative,
since $\sinh(2x)/(2x)$ strictly increases. As $q(0)=q'(0)=0$, this
implies $q$ takes its minimum over $[0,2]$ at an endpoint.
Furthermore
\[
 q(2)=2-3\log2+3\log(1+e^{-4})+4/(e^4+1)>0 .
\]
Indeed $\log(1+t)\ge t/(1+t)$, $\log2<7/10$ and $e^4<56$.
Also $\psi(x)>0$ for $x>0$ since $\tanh x<x$.

For $g\ge5$ we have $gu\le 5\operatorname{arctanh}(3^{1/5}-1)
 <5\operatorname{arctanh}(1/4)\le 4/3$ whenever $(1+a)^g\le3$.
The first bound follows by convexity of
$y\mapsto\operatorname{arctanh}(e^y-1)$ and its vanishing at zero;
the last uses $\operatorname{arctanh} t\le t/(1-t^2)$.
Since $r/g<\sqrt\alpha\le\sqrt2$, also $ru<2$.
Write $b=\alpha^{1/3}$. The quadratic defining $r$ shows that
$r/g\ge b$ if and only if $g\ge (b^2+1)/(b(b-1))$. This last
quantity is at most $6n-4=(2b^3+4)/(b^3-1)$, because after clearing
the positive denominators and dividing by $b-1$ the difference has numerator
$(b-1)^2(b^2+b-1)>0$. In particular $g\ge6n-3$ implies
$r/g\ge\alpha^{1/3}>1$. Integrating the logarithmic derivative of
$\psi$ from $gu$ to $ru$ gives
$\psi(ru)\ge(r/g)^3\psi(gu)\ge\alpha\psi(gu)$.
This proves the desired inequality, including $u=0$ by continuity.

\paragraph{Two cycles at every odd length.}
For $n=2$, the budget $h(h+1)\le 2g(g-1)$ is an exact commonness
criterion for the indicated cycle/forest class at every odd $g$, except
that $(g,h)=(3,3)$ is uncommon despite equality. For $g\ge9$ this is
the theorem. For $g=3,5,7$, the maximal forest sizes allowed by our
claim are $h=2,5,8$, respectively. By the monotonicity in $h$ in
\eqref{eq:oddholder}, it suffices to check these three values when
$(1+a)^g\le3$. Write $x=a^2$. The identity
$f_{-h}(a)=f_h(a)/(1-x)^h$ reduces the task to
$f_g(a)^2(1-x)^h\ge f_h(a)$.
For $g=3$, we have $x<1/4$ and
$(1+3x)^2(1-2x)-(1+x)=3x-3x^2-18x^3\ge0$.
For $g=h=5$, $x<1/16$ and
$f_5(a)(1-x)^5\ge(1+10x)(1-5x)\ge1$.
For $(g,h)=(7,8)$ we have $x\le(4/21)^2<1/25$ by the estimate on $gu$.
Using $f_7(a)\ge1+21x$ and $(1-x)^8\ge1-8x$ yields
\[
 f_7(a)^2(1-x)^8-f_8(a)
 \ge6x+35x^2-3556x^3-x^4\ge0 .
\]
Finally at $(g,h)=(3,3)$ take the regular two-block kernel from the
first proof with $z^3=(1-a)^3-(1+a)^3$ for small positive $a$.
Then the normalized colour sum is $(1-a^2)^3(1+3a^2)<1$
for any placement of the three bridges. This proves the exception.

\section{Pendant forests on triangle vertex-trees}
\label{sec:pendant-forests}

A \emph{triangle vertex-tree} starts with a triangle. At each subsequent
step we glue one vertex of a fresh triangle to one vertex of the graph
constructed so far. We call the resulting graph the \emph{core}. A
pendant forest on the core is obtained by adding vertex-disjoint rooted
trees and identifying each root with a core vertex. Several roots may
be identified with the same vertex. Write $r$ for the total number of
new edges and $r_0$ for the number of new edges incident with the core.

\paragraph{Theorem.}
Suppose that the core has $k$ triangles. The graph $H$ obtained by adding
a pendant forest is common whenever
\begin{equation}
   \frac{10}{19}r+(r-r_0)\le k-1.
   \label{eq:forest-suffices}
\end{equation}
In particular, one may add up to $19(k-1)/10$ pendant leaves at
arbitrary core vertices. Every pendant forest with $r\le19k/29$
edges also satisfies the conclusion.

For the last statement, a nonempty pendant forest has $r_0\ge1$.
Grzesik, Lee, Lidick\'y and Volec proved commonness for triangle-trees
and obtained resistance to pendant trees using edge identifications
\cite{GLLV}. Lee and Noel proved that a triangle vertex-tree with
sufficiently many further tree edges is uncommon, giving an upper
bound of $1.9665k$ for this construction \cite{LeeNoel}.
The lower bound for arbitrary placements of pendant leaves here is
$1.9k-O(1)$. The coupling below uses the entropy method for gluing
graph homomorphisms, as in \cite{BMN}.

\paragraph{A scalar inequality.}
Put $a=19/10$ and $\phi(u)=u\log u-u+1$, with $0\log0=0$.
If $-1<f<1$ and $0\le u_\pm\le 2(1\pm f)^2$, then
\begin{equation}
 \frac12\sum_{\sigma\in\{-1,1\}}
 \bigl[\phi(u_\sigma)+a u_\sigma\log(1+\sigma f)\bigr]
 \ge -3f^2 .
 \label{eq:forest-scalar}
\end{equation}
To see this, write $x=|f|$. For $w>0$ the minimum of
$\phi(u)+au\log w$ over $u\ge0$ is $1-w^{-a}$.
Consequently it suffices for $0\le x\le 9/40$ to show that
\[
 \frac{(1+x)^{-a}+(1-x)^{-a}-2}{2x^2}<3
\]
with the value at zero understood as a limit. The binomial series
contains only even powers after addition, with positive coefficients.
Thus the quotient is increasing on this interval. At $x=9/40$ the
bound follows from
\[
 (40/49)^{19/10}<6801/10000,\qquad
 (40/31)^{19/10}<16231/10000.
\]
Both comparisons follow by raising each side to the tenth power, and
$(6801+16231)/10000<2+6(9/40)^2$.

For $9/40\le x<1$, use the same unrestricted minimum for the colour
with $w=1+x$. For the colour with $w=1-x$ use $\phi\ge0$ and
$u\le2(1-x)^2$. Twice the left side of \eqref{eq:forest-scalar} is
therefore at least
\[
 1-(1+x)^{-a}+2a(1-x)^2\log(1-x).
\]
Taylor's theorem and the power series for the logarithm give
\[
 1-(1+x)^{-a}\ge ax-\frac{a(a+1)}2x^2,\qquad
 -\log(1-x)\le x+\frac{x^2}{2(1-x)} .
\]
After adding $6x^2$, the resulting lower bound is
\[
 x\left(-a+\frac{1789}{200}x-ax^2\right).
\]
The factor in parentheses is increasing on $[9/40,1]$ and equals
$263/16000$ at $9/40$. This proves \eqref{eq:forest-scalar}.

\paragraph{Proof of the theorem.}
Given a graphon $W$, let $U=2W-1$, put
$f(x)=\int U(x,y)\,dy$, and set $s=\int f(x)^2\,dx$.
We work with the two normalized colour kernels $V=1+U$ and $V=1-U$.
We may assume that $W$ is bounded away from $0$ and $1$, by first
replacing $W$ with $(1-\varepsilon)W+\varepsilon/2$ and then taking
$\varepsilon\downarrow0$. Homomorphism densities of a fixed graph
converge under this approximation.

For a fixed colour, write
\begin{align*}
 w(x)&=\int V(x,y)\,dy, & p&=\int w,\\
 \tau(x)&=\int V(x,y)V(y,z)V(z,x)\,dy\,dz, & T&=\int\tau.
\end{align*}
The colour determines $w=1+f$ or $w=1-f$. Since $0\le V\le2$,
we have $\tau(x)\le2w(x)^2$. The probability density
$V(x,y)V(y,z)V(z,x)/T$ on a triangle has the same one-vertex marginal
$\pi(x)=\tau(x)/T$ at all three vertices.

We construct a joint law for the images of the vertices of $H$.
Sample the first triangle with the preceding density. Each time a new
triangle is attached, sample its two new vertices conditional on the
already sampled image of its gluing vertex under the same triangle law.
Every core vertex then has marginal $\pi$. To extend this law along
each rooted tree, sample every child from its parent's image under the
transition kernel
\[
 P(x,dy)=\frac{V(x,y)}{w(x)}\,dy .
\]
Children are conditionally independent given the core and their
ancestors. Write $D(\nu\Vert\eta)$ for relative entropy and let
$\lambda$ denote Lebesgue measure. Let
$\mu(dx)=w(x)\,dx/p$, a stationary probability measure for $P$ by
symmetry of $V$.

In the density of this joint law, each new triangle contributes its
triangle density divided by its gluing marginal $\pi$. Each oriented
forest edge contributes its edge weight divided by $w$ at its parent.
Thus $t(H,V)$ is $T^k$ times the expectation under this law of the
product of the $k-1$ gluing marginals and the $r$ parent degrees.
Jensen's inequality for the logarithm gives
\begin{equation}
 \log t(H,V)\ge k\log T+(k-1)D(\pi\Vert\lambda)
   +\sum_{e}\mathbb E_{\pi P^{j(e)}}\log w,
 \label{eq:forest-jensen}
\end{equation}
where $j(e)$ is the distance of the parent of the forest edge $e$ from
the core. Here a density such as $\pi$ also denotes its probability
measure.

For $j=0$ the summand is $\mathbb E_\pi\log w$. For every $j\ge1$,
the entropy variational inequality with test function $-\log w$
and contraction of relative entropy under a Markov kernel give
\begin{align*}
 \mathbb E_{\pi P^j}\log w
 &\ge -D(\pi P^j\Vert\mu)-\log\mathbb E_\mu(1/w)\\
 &\ge -D(\pi\Vert\mu)+\log p
   =\mathbb E_\pi\log w-D(\pi\Vert\lambda).
\end{align*}
The middle inequality uses $\mu P^j=\mu$ and
$\mathbb E_\mu(1/w)=1/p$. Exactly $r-r_0$ edges have $j(e)\ge1$.
With $c=k-1-(r-r_0)$, \eqref{eq:forest-jensen} implies
\[
  t(H,V)\ge T^k
     \exp\bigl(cD(\pi\Vert\lambda)+r\mathbb E_\pi\log w\bigr).
\]
Factor out $T$ and use $\exp(y)\ge1+y$ on the remaining factor.
Since $T D(\pi\Vert\lambda)=\int\tau\log\tau-T\log T$, expansion
yields
\[
 t(H,V)\ge kT-(k-1)+(k-1-c)\phi(T)
                +c\int\phi(\tau)+r\int\tau\log w .
\]
Condition \eqref{eq:forest-suffices} says $c\ge r/a$. Both
$k-1-c$ and $\phi$ are nonnegative. Averaging the last bound over the
two colours and applying \eqref{eq:forest-scalar} pointwise therefore
gives
\[
 \frac{t(H,1+U)+t(H,1-U)}2
  \ge k\,\frac{t(K_3,1+U)+t(K_3,1-U)}2-(k-1)-\frac{3r}{a}s .
\]
Expanding the triangle densities, the constant term is $1$ and
each of the three two-edge subgraphs contributes $s$ to their average.
Consequently
\[
 \frac{t(H,1+U)+t(H,1-U)}2
 \ge 1+3(k-r/a)s\ge1 .
\]
Rescaling the edge weights by $1/2$ proves commonness.

\paragraph{AI declaration.}
The proposed mathematics and draft proofs were generated with Astra 6.2 Ultra from questions and follow-up directions by Jonathan Noel. AI also assisted in assembling the manuscript and checking the references. This is a draft for a team to check, explain and revise. No independent verification by Jonathan Noel or other proposed team members is claimed.

\end{document}